\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,66,86}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Daniel Cahill},pdftitle={Subset sums and tree width for positive pairwise tensors}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Subset sums and tree width\\[3pt] for positive pairwise tensors\par}
\vspace{8pt}
{\large Daniel Cahill}\par
\vspace{3pt}
{\small 21 December 2026}
\end{center}
\begin{abstract}
For the binary tensor $F(x)=t^{\sum_{i<j}a_i a_j x_i x_j}$ with real weights, at least two of them nonzero, and $t>0$, $t\ne1$, the rank across a cut is the smaller number of distinct subset sums on its two sides. We show that the least possible maximum cut rank $R$ over subcubic decomposition trees equals the least possible maximum subset-sum count in a three-part partition. The total number of subset sums is at most $R^3$, with equality for infinitely many examples. Even with distinct positive integer weights, the defect of submodularity of the logarithmic cut rank can grow linearly in the number of variables.
\end{abstract}

\section{Cut ranks from subset sums}

Let $V=\{1,\ldots,n\}$, $n\ge2$. Fix real numbers $a_i$ and a real parameter
$t>0$ with $t\ne1$. For $x\in\{0,1\}^V$ and $S\subseteq V$ put
\[
 F(x)=t^{\sum_{i<j}a_i a_j x_ix_j},\qquad
 \Sigma(S)=\left\{\sum_{i\in I}a_i:I\subseteq S\right\},\qquad
 D(S)=|\Sigma(S)|.
\]
Every entry of $F$ is positive. Write $\rho(S)$ for the real matrix rank of
the flattening whose rows are assignments on $S$ and whose columns are assignments
on $\bar S=V\setminus S$. We ask how the arithmetic of the weights controls
this rank when many cuts must be chosen at once.

\begin{lemma}\label{cut}
For every $S\subseteq V$,
$\rho(S)=\min\{D(S),D(\bar S)\}$.
\end{lemma}
\begin{proof}
Terms of the exponent internal to one side contribute invertible row or column
scalings. The remaining cross term is
$(\sum_{i\in S}a_ix_i)(\sum_{j\in\bar S}a_jx_j)$.
Deleting repeated rows and columns therefore leaves the matrix
\[
 (t^{uv})_{u\in\Sigma(S),\,v\in\Sigma(\bar S)} .
\]
This is a generalised Vandermonde matrix with bases $t^u$ and exponents $v$.
One can apply total positivity after ordering each list~\cite[Example 2.3]{BGKP}.
Here is a direct rank argument.

Choose $m=\min\{D(S),D(\bar S)\}$ distinct sums from each side. If the
resulting square submatrix were singular, a nonzero combination of the
functions $e^{(v\log t)y}$ would vanish at the $m$ distinct chosen values $y=u$.
A combination with $s$ nonzero coefficients and distinct real exponents
has at most $s-1$ distinct real zeros. For $s=1$ this is immediate. Otherwise
divide by the exponential of smallest exponent and differentiate. This leaves
$s-1$ nonzero terms, so the assertion follows by induction and Rolle's theorem.
Since $s\le m$, the assumed singularity is impossible.
\end{proof}

The lemma also applies to an empty side, for which $D(\varnothing)=1$.
It requires the factorisation of the interaction coefficients as $a_i a_j$.
In particular, its use below depends on that structure even when all weights
are positive.

\newpage
\section{Replacing a tree by three parts}

A decomposition tree is a finite tree of maximum degree three with leaves
labelled bijectively by $V$. We allow the one-edge tree for $n=2$. An edge $e$
separates the labels into two sets, either of which may be denoted $S_e$ since
$\rho$ is symmetric. Define
\[
 R=\min_{\mathcal T}\max_{e\in E(\mathcal T)} \rho(S_e).
\]
After normalising $F$ as a pure state, $\log_2 R$ is its Schmidt-rank width
in the convention of Van den Nest et al.~\cite[Eq.~(2)]{VdN}. Suppressing
degree-two vertices changes no cut. The next result computes this width in
terms of a partition problem for the weights.

\begin{theorem}\label{tree}
Suppose at least two weights are nonzero. Allowing empty parts, one has
\[
 R=\min_{V=S_1\sqcup S_2\sqcup S_3}\ \max_{1\le j\le3}D(S_j),
 \qquad D(V)\le R^3 .
\]
For every positive integer $k$ there are $3k$ weights with $R=2^k$ and
$D(V)=R^3$.
\end{theorem}
\begin{proof}
The cut isolating
a nonzero weight has rank two by Lemma~\ref{cut}, so $R\ge2$.
Choose an optimal tree. On each edge, if a side has more than $R$ distinct
sums, orient the edge towards that side. The lemma excludes a conflict.
Orient any remaining edges arbitrarily.

A finite directed tree has a sink, as following outgoing edges must terminate.
At an internal sink the branches give at most three sets of leaves, each with
at most $R$ sums. Otherwise an edge would point away from the sink. At a leaf
sink use the singleton and its complement. The singleton has at most two sums
and the complement at most $R$ by the orientation rule. Adding empty parts
as needed gives a partition with maximum at most $R$.

Conversely, given a partition, split each nonempty part into a rooted binary
tree with those leaves, using a lone leaf for a singleton. For three nonempty
parts join their roots to a central vertex. For two, connect the roots by an
edge. For one, use the tree on that part alone. Every edge has a side contained
in one part. Since $D$ is monotone under inclusion, Lemma~\ref{cut} bounds
each rank by the largest part count. This proves the equality.

Each global sum is a sum of one element from each $\Sigma(S_j)$, so an optimal
partition gives $D(V)\le\prod_j D(S_j)\le R^3$.
Take weights $2^0,2^1,\ldots,2^{3k-1}$ in successive powers of two.
Then $D(S)=2^{|S|}$. Every partition has a part of size at least $k$, and three
equal parts attain the bound. This proves sharpness.
\end{proof}

\noindent\textbf{Degenerate weights.} If exactly one weight is nonzero, every
cut has rank one, yet the part containing that weight has two sums. If all
weights vanish, every count and every rank equals one. These cases explain the
hypothesis in Theorem~\ref{tree}.

\newpage
\section{An unbounded submodularity defect}

General failures of strong subadditivity for logarithms of ranks are known
\cite[p.~2]{CHLW}. For log cardinalities of sumsets, Madiman, Marcus and
Tetali~\cite[Remark 5]{MMT} discuss an example due to Ruzsa. Here each
summand set has the special form $\{0,a_i\}$, and the same weights determine
every pair interaction in $F$.

\begin{theorem}
For each $m\ge1$ there are $13m$ distinct positive integer weights and sets
$A,B\subseteq V$ such that, for every allowed $t$,
\[
 \frac{\rho(A\cap B)\rho(A\cup B)}{\rho(A)\rho(B)}
 =\left(\frac{25\cdot34}{28\cdot29}\right)^m>1 .
\]
Thus the amount by which $\log_2\rho$ violates submodularity grows linearly
with the number of variables in this family.
\end{theorem}

\begin{proof}
Start with the five common weights $C=\{4,5,6,7,8\}$. Their subset sums are
$\{0\}\cup[4,26]\cup\{30\}$, with integer intervals throughout. Indeed, the
singles give $[4,8]$ and the pairs give $[9,15]$. Taking complements in $C$
gives the rest. Adjoining a weight $u$ takes the union of a sumset with its
translate by $u$. Applying this rule gives
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Extra weights} & \text{Sums with the common weights} & \text{Count}\\
\midrule
\varnothing & \{0\}\cup[4,26]\cup\{30\} &25\\
1 & \{0,1\}\cup[4,27]\cup\{30,31\} &28\\
2 & \{0,2\}\cup[4,28]\cup\{30,32\} &29\\
1,2 & [0,33] &34\\
\bottomrule
\end{array}
\]

Use $m$ blocks, multiplying the seven weights in block $j$ by $34^j$ for
$0\le j<m$. Both $A$ and $B$ contain all common indices. In each block
$A$ also takes the index for $1$ and $B$ the index for $2$, before scaling.
The seven unscaled weights sum to $33$, so different blocks occupy distinct
base-$34$ digits without carries. Uniqueness of the digit expansion gives
counts $25^m,28^m,29^m,34^m$ for $A\cap B,A,B,A\cup B$, respectively.

Outside the union put $6m$ further weights $34^m2^\ell$, $0\le\ell<6m$.
These are distinct and larger than all block weights, which are themselves
distinct. Each complement has at least $2^{6m}>34^m$ sums. Lemma~\ref{cut}
therefore turns all four counts into ranks, giving the displayed ratio.
Taking the logarithm proves the final claim.
\end{proof}

\end{document}